\documentclass[11pt]{amsart}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{etoolbox}
\usepackage{xcolor}
\usepackage[colorlinks]{hyperref}
\definecolor{linkblue}{rgb}{0.1,0.2,0.55}
\hypersetup{linkcolor=black, citecolor=black, urlcolor=linkblue}
\usepackage[margin=1.15in]{geometry}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\FifteenDiameter}{16}

\newcommand{\FifteenDistance}{16}
\newcommand{\FifteenEdges}{367{,}920}
\newcommand{\FifteenGainLast}{8}

\newcommand{\FifteenLayers}{1,\ 15,\ 102,\ 474,\ 1593,\ 3831,\ 5504,\ 10144,\ 9856,\ 6208,\ 3072,\ 3837,\ 3203,\ 1016,\ 184,\ 15,\ 1}

\newcommand{\FifteenPairs}{1{,}203{,}221{,}040}
\newcommand{\FifteenPrismatoidFacets}{49{,}056}
\newcommand{\FifteenVertices}{49{,}056}
\newcommand{\FourteenDiameter}{15}

\newcommand{\FourteenDistance}{15}
\newcommand{\FourteenEdges}{195{,}776}
\newcommand{\FourteenGainEnd}{8}
\newcommand{\FourteenGainLast}{7}

\newcommand{\FourteenGainLevels}{1,\ 14,\ 104,\ 446,\ 1267,\ 2448,\ 3520,\ 3808}
\newcommand{\FourteenGainVertices}{11{,}608}
\newcommand{\FourteenLayers}{1,\ 14,\ 92,\ 406,\ 1307,\ 2836,\ 2912,\ 6112,\ 6336,\ 3520,\ 1824,\ 1629,\ 798,\ 164,\ 16,\ 1}

\newcommand{\FourteenMaxCoefficient}{4{,}626}
\newcommand{\FourteenPairs}{391{,}090{,}528}
\newcommand{\FourteenPairsAtDistanceFourteen}{146}
\newcommand{\FourteenPrismatoidFacets}{27{,}968}

\newcommand{\FourteenSecondMaxCoefficient}{2{,}246{,}778}

\newcommand{\FourteenSecondPairRows}{1,\ 2,\ 3,\ 4,\ 5,\ 6,\ 7,\ 8,\ 12,\ 16,\ 21,\ 23,\ 25,\ 27}
\newcommand{\FourteenSecondVertices}{27{,}175}
\newcommand{\FourteenVertices}{27{,}968}
\newcommand{\FourteenWalk}{(26,21),\ (12,27),\ (20,25),\ (15,23),\ (19,4),\ (11,10),\ (16,9),\ (4,7),\ (13,8),\ (24,6),\ (22,5),\ (28,4),\ (17,3),\ (14,2),\ (18,1)}
\newcommand{\FourteenWalkIdleEdge}{8}
\newcommand{\FourteenWalkIdleEnter}{7}
\newcommand{\FourteenWalkIdleLeave}{4}

\newcommand{\NineteenDeletionMinPaths}{4}
\newcommand{\NineteenDeletionMinRows}{2 and 5}
\newcommand{\NineteenDeletionWidth}{5}
\newcommand{\NineteenFacetLayers}{1,\ 23,\ 40,\ 52,\ 36,\ 17,\ 6}
\newcommand{\NineteenFacets}{175}
\newcommand{\NineteenFiveDecimalsWidth}{6}
\newcommand{\NineteenFourDecimalsWidth}{5}
\newcommand{\NineteenGrid}{3{,}293}
\newcommand{\NineteenLateral}{173}

\newcommand{\NineteenPatternArrows}{16}

\newcommand{\NineteenPatternLower}{4}
\newcommand{\NineteenPatternLowerRows}{14, 15, 17, 19}
\newcommand{\NineteenPatternUpper}{4}
\newcommand{\NineteenPatternUpperRows}{1, 4, 6, 8}
\newcommand{\NineteenRidges}{455}

\newcommand{\NineteenTypeA}{23}
\newcommand{\NineteenTypeB}{65}
\newcommand{\NineteenTypeC}{63}
\newcommand{\NineteenTypeD}{22}
\newcommand{\NineteenfVector}{(19, 147, 410, 455, 175)}
\newcommand{\TwentyDeletionMinPaths}{4}
\newcommand{\TwentyDeletionWidth}{5}
\newcommand{\TwentyFacetTwoCycles}{3}
\newcommand{\TwentyFacets}{190}
\newcommand{\TwentyLateral}{188}
\newcommand{\TwentyPatternArrows}{25}
\newcommand{\TwentyPatternLower}{4}
\newcommand{\TwentyPatternUpper}{6}
\newcommand{\TwentyRidges}{495}
\newcommand{\TwentyScale}{10{,}000}
\newcommand{\TwentySecondfVector}{(20, 161, 452, 501, 192)}
\newcommand{\TwentyThreeDecimalsWidth}{5}
\newcommand{\TwentyTwoCycleLower}{13}
\newcommand{\TwentyTwoCycleLowerFacet}{11, 13, 15, 17}
\newcommand{\TwentyTwoCycleUpper}{2}
\newcommand{\TwentyTwoCycleUpperFacets}{\{2, 6, 7, 8\}, \{2, 6, 7, 9\} and \{2, 7, 8, 9\}}
\newcommand{\TwentyTypeA}{26}
\newcommand{\TwentyTypeB}{70}
\newcommand{\TwentyTypeC}{68}
\newcommand{\TwentyTypeD}{24}
\newcommand{\TwentyfVector}{(20, 159, 446, 495, 190)}

\newcommand{\FourteenPublicCommit}{\texttt{0d3216d}}
\newcommand{\FourteenPublicDate}{28 November 2026}
\newcommand{\FourteenPublicTree}{https://github.com/valenvenk/solved-problems/tree/0d3216dec08ecab5b23ac5e04bc3df1cf0e60011/preprints/A-counterexample-to-the-Hirsch-conjecture-in-dimension-14-November-28-2026}

\newcommand{\paperauthor}{Valen Venkatesh}
\newcommand{\paperaddress}{}
\newcommand{\repourl}{\url{https://github.com/valenvenk/solved-problems}}
\newcommand{\Qtw}{Q_{20}}
\newcommand{\Pfif}{P_{15}}
\newcommand{\paperdate}{29 November 2026}
\newcommand{\cmd}[1]{\par\smallskip\noindent\texttt{\$ #1}\par}
\newcommand{\out}[1]{{\leftskip1.5em\noindent\texttt{#1}\par}}
\newcommand{\brk}{\ \char92\newline\hspace*{2em}}
\newcommand{\cmdhead}[1]{\par\medskip\noindent{\normalfont\itshape #1}\par}

\title{A counterexample to the Hirsch conjecture in dimension 14}
\author[]{\paperauthor}% the empty option: the page headers carry the title, not the name
\ifx\paperaddress\empty\else\address{\paperaddress}\fi
\email{valen@venkyh.com}
\date{}
\makeatletter
\apptocmd{\@setauthors}{\par\vspace{4pt}{\centering\footnotesize\paperdate\par}}{}{}
\let\ruleunderscore\_
\renewcommand{\_}{\ifdim\fontdimen3\font=0pt \char95 \else\ruleunderscore\fi}
\makeatother
\hypersetup{pdftitle={A counterexample to the Hirsch conjecture in dimension 14},
  pdfauthor={\paperauthor}}

\begin{document}
\raggedbottom

\begin{abstract}
We give a bounded counterexample to the Hirsch conjecture in dimension 14: a
simple polytope with 28 facets whose graph has diameter 15. It is defined by
28 explicit inequalities with integer coefficients of absolute value at most
$\FourteenMaxCoefficient$, and it has $\FourteenVertices$ vertices. Santos
disproved the bounded conjecture in 2010 in dimension 43, and the smallest
dimension we found in work by other authors is 19. Our polytope comes
from a 5-dimensional prismatoid of width 6 with 19 vertices. A second
width-6 prismatoid has 20 vertices, answers Santos's 2010 question and
yields a counterexample in dimension 15. From the printed coordinates, Lean~4 proves both
prismatoid widths and the exact graph diameters of the two polytopes
using only its three standard axioms (Section~\ref{sec:verification}).
\end{abstract}

\maketitle

\begin{quote}\small
\textbf{Statement of provenance.}
Valen Venkatesh directed this work, provided the compute, and chose to
publish this paper and its verification files. The proofs and the Lean code
came out of an AI-assisted workflow that he designed, in which Claude
\mbox{Fable~5.2} (Anthropic, in Claude Code) and \mbox{GPT-6.2} Astra
(OpenAI, in Codex) worked together. The two models also
wrote the search programs and the exact checkers and did the literature
searches, and each checked what the other had produced. The first draft of
this paper was written by an LLM.

Appendix~\ref{app:commands} gives commands to reproduce the computations
used to verify the stated results. Section~\ref{sec:verification} says what
Lean~4 (version 4.36.0) proves, what it trusts and what lies outside it.

% The commit and the date of the dimension-14 result come from public_commit.tex.
% The dates are those of the commits, in Pacific time.
The dimension-15 result was first published on GitHub, at \repourl, in
commit \texttt{6ec8e14} on 27 November 2026, and the geometric Lean proof of
its pole distance in commit \texttt{fd043e3} on the same day. The dimension-14 result was first
published there in commit \FourteenPublicCommit{} on \FourteenPublicDate.
This is an unrefereed proof.
\end{quote}

\section{Introduction}

In 1957 Warren M.~Hirsch proposed a bound on the number of edge steps
between vertices of a convex polyhedron. George B.~Dantzig published the
question in 1963~\cite[pp.~160, 168]{dantzig}, as quoted by Klee and Walkup~\cite[p.~54]{klee-walkup}. The bound is $n-d$ for a $d$-dimensional polyhedron with $n$ facets.
Klee and Walkup gave an unbounded 4-dimensional polyhedron with eight
facets and diameter five in 1967~\cite{klee-walkup}. We study the bounded
case. Santos's 2010 counterexample, published in 2012, has dimension 43,
86 facets and diameter at least 44~\cite{santos}. His construction uses a
5-dimensional prismatoid with 48 vertices and width six. The table lists
starting prismatoids and the dimensions obtained from them by the strong
$d$-step theorem.

\begin{center}
\begin{tabular}{rrl}
\toprule
vertices $v$ & dimension $v-5$ & source \\
\midrule
48 & 43 & Santos~\cite[Theorem~3.1]{santos} \\
28 & 23 & Matschke, Santos and Weibel~\cite[Corollary~2.9]{msw} \\
25 & 20 & Matschke, Santos and Weibel~\cite[Theorem~2.14]{msw} \\
24 & 19 & \'Swirszcz et al.~\cite[Section~4.1 and Appendix~A.13]{hopper} \\
\textbf{20} & \textbf{15} & this paper, Section~\ref{sec:twenty} \\
\textbf{19} & \textbf{14} & this paper, Sections~\ref{sec:prismatoid} and~\ref{sec:polytope} \\
\bottomrule
\end{tabular}
\end{center}
\smallskip

\noindent
The 20-dimensional counterexample of Matschke, Santos and Weibel has 40
facets and 36,425 vertices. They give vertex coordinates for its
polar~\cite[Theorem~1.3 and Table~1]{msw}. \'Swirszcz et al.\ give coordinates
for their 24-vertex prismatoid, which yields a counterexample in dimension
19~\cite{hopper}. In work by other authors, our literature searches of 26
and 28~November 2026 found no bounded counterexample below dimension 19 and no
explicit inequalities or vertex coordinates for one below dimension 20. Davies et al.\ give 5-prismatoids with
$16k+24$ vertices and width at least $5+k$, for every
$k\ge1$~\cite[Theorem~1.1 and Lemma~3.6]{drums}.

When he announced his counterexample, Santos asked whether there are
5-prismatoids with, say, 20 vertices that need more than five steps from
one base to the other. He observed that a positive answer would give
counterexamples in dimension 15 instead of
43~\cite[Section~3, item~2, p.~535]{santos-gaceta}. The prismatoid in
Table~\ref{tab:points20} answers this question with 20 vertices and width six (Theorem~\ref{thm:prismatoid20}). The prismatoid in
Table~\ref{tab:points19} has 19 vertices and width six
(Theorem~\ref{thm:prismatoid19}).

The Hirsch bound holds for bounded polytopes in dimensions $d\le3$
and whenever $n-d\le6$~\cite{klee,klee-walkup,bremner-schewe}. It also
holds for $n\le12$~\cite{bremner-schewe,bdhs}. In particular, $(d,n)=(4,12)$
and $(5,12)$ both have maximum diameter seven~\cite{bdhs}. So a bounded
counterexample has $d\ge4$ and $n-d\ge7$, and the smallest dimension of
one is at most $14$ by Corollary~\ref{cor:hirsch14}. A convex 5-prismatoid
of width six with $v$ vertices gives, by the strong $d$-step theorem, a
counterexample of dimension $v-5$ with $2(v-5)$ facets. Hence $v\ge12$.

Criado and Santos found four topological 4-prismatoids with 14 vertices
and width larger than five~\cite[Section~5, Tables~2--5]{criado-santos}. Here the
dimension is that of the abstract complex modelling the lateral boundary
of a geometric 5-prismatoid.
Pfeifle gave nonrealizability certificates for these four combinatorial
types~\cite{pfeifle}. Gouveia, Macchia and Wiebe ruled out convex
realizations of all four and of the 36 types with 15 vertices in the
same collection~\cite[Proposition~19]{gmw}.

\begin{theorem}\label{thm:prismatoid19}
The convex hull $Q$ of the 19 points of Table~\ref{tab:points19} is a
$5$-dimensional prismatoid with the bases $Q\cap\{x_5=1\}$ and
$Q\cap\{x_5=-1\}$. It has $19$ vertices and \NineteenFacets{} facets, and its
width is~$6$.
\end{theorem}

\begin{corollary}\label{cor:hirsch14}
There is a polytope of dimension $14$ with $28$ facets whose graph has
diameter at least $15$.
\end{corollary}

Applying the strong $d$-step theorem (Theorem~\ref{thm:dstep}) with
$(d,n,l)=(5,19,6)$ gives dimension $19-5=14$, $2(19-5)=28$ facets and
diameter at least $6+19-2\cdot 5=15$, as in Corollary~\ref{cor:hirsch14}.
The following theorem gives an explicit example defined by inequalities.

\begin{theorem}\label{thm:polytope}
Let $p_1,\dots,p_{28}\in\mathbb{Z}^{14}$ be the rows of
Table~\ref{tab:polytope}, and let
\[
  P=\{\,y\in\mathbb{R}^{14} : p_i\cdot y\le 1 \text{ for } i=1,\dots,28\,\}.
\]
Then $P$ is a simple polytope of dimension $14$ with exactly $28$ facets,
\FourteenVertices{} vertices and \FourteenEdges{} edges. The points
$e_{14}=(0,\dots,0,1)$ and $-e_{14}$, its \emph{poles}, are vertices of $P$,
and their distance in the graph of $P$ is exactly $\FourteenDistance$. Thus the diameter of $P$ is at
least $\FourteenDistance>28-14$.
\end{theorem}

\begin{proposition}\label{prop:diameter}
The diameter of $P$ is exactly $\FourteenDiameter$. Among the
$\FourteenPairs$ unordered pairs of distinct vertices of $P$, exactly two are at
distance $\FourteenDiameter$. One is $\{e_{14},-e_{14}\}$. In the other,
one vertex is tight on rows \FourteenSecondPairRows{} of
Table~\ref{tab:polytope}, and the other is tight on the complementary $14$ rows.
\end{proposition}

\begin{theorem}\label{thm:prismatoid20}
The convex hull $\Qtw$ of the 20 points of Table~\ref{tab:points20} is a
$5$-dimensional prismatoid with the bases $\Qtw\cap\{x_5=1\}$ and
$\Qtw\cap\{x_5=-1\}$. It has $20$ vertices and \TwentyFacets{} facets, and its
width is~$6$.
\end{theorem}

\begin{corollary}\label{cor:hirsch15}
There is a polytope of dimension $15$ with $30$ facets whose graph has
diameter at least $16$.
\end{corollary}

\begin{theorem}\label{thm:polytope15}
Let $q_1,\dots,q_{30}\in\mathbb{Z}^{15}$ be the rows of
Table~\ref{tab:polytope15}, and let
\[
  \Pfif=\{\,y\in\mathbb{R}^{15} : q_i\cdot y\le 1 \text{ for } i=1,\dots,30\,\}.
\]
Then $\Pfif$ is a simple polytope of dimension $15$ with exactly $30$ facets,
\FifteenVertices{} vertices and \FifteenEdges{} edges. Its diameter is
$\FifteenDiameter>30-15$, and its poles $e_{15}=(0,\dots,0,1)$ and $-e_{15}$
form the only unordered pair of vertices at this distance.
\end{theorem}

Corollary~\ref{cor:hirsch15} follows from Theorem~\ref{thm:prismatoid20} by
Theorem~\ref{thm:dstep} with $(d,n,l)=(5,20,6)$. Theorem~\ref{thm:polytope15}
gives an explicit example. The product $P\times[0,1]$ gives another example
for Corollary~\ref{cor:hirsch15}. By Theorem~\ref{thm:polytope}, it is simple,
has dimension $15$ and has $30$ facets. Graph distances in the factors add,
so $(e_{14},0)$ and $(-e_{14},1)$ are $\FourteenDistance+1=16$ edges apart.
Unlike $Q$, the prismatoid $\Qtw$ has a directed two-cycle in its incidence
pattern (Section~\ref{sec:patterns}).

The proofs use exact arithmetic on the listed points and inequalities
(Sections~\ref{sec:prismatoid} to~\ref{sec:verification}).
Section~\ref{sec:search} describes the searches.

On the separate polynomial Hirsch question, a November
2026 preprint by OpenAI reports a family of bounded simple rational
polytopes, one for every sufficiently large facet count $n$, whose graph
diameters grow faster than every fixed power of $n$~\cite{openai}.

\section{Prismatoids and the strong \texorpdfstring{$d$}{d}-step theorem}

\begin{definition}[{Santos~\cite[Definitions~2.1 and~2.5]{santos}}]
A \emph{prismatoid} is a polytope $Q$ with two designated parallel facets
$Q^+$ and $Q^-$ whose union contains every vertex. These facets are its
\emph{bases}. Its \emph{width} is the minimum number of ridge crossings
in a path of facets from $Q^+$ to $Q^-$. A ridge is a face of codimension
two, and two distinct facets are adjacent in the dual graph when they
share a ridge.
\end{definition}

\begin{theorem}[{Santos~\cite[Theorem~2.6]{santos}, strong $d$-step theorem for prismatoids}]\label{thm:dstep}
Let $Q$ be a prismatoid of dimension $d$ with $n$ vertices and width $l$.
Then there is a prismatoid $Q'$ of dimension $n-d$ with $2n-2d$ vertices and
width at least $l+n-2d$. In particular, if $l>d$ then the polar of $Q'$
(taken about an interior point) has dimension $n-d$, has $2(n-d)$ facets
and has diameter larger than $n-d$.
\end{theorem}

Polarity exchanges facets with vertices and ridges with edges. The width
of $Q'$ is therefore the distance between the two vertices dual to its bases.

When $n>2d$, at least one base is not a simplex. Santos suspends a vertex
of the opposite base, replacing it by the endpoints of a segment in a new
coordinate direction. A sufficiently small, suitably chosen perturbation
of the nonsimplex base makes it a facet again. The proof allows a preliminary
generic perturbation within this base before one of its vertices moves
in the new direction.
The resulting prismatoid has dimension $d+1$, $n+1$ vertices and width at
least $l+1$. After $n-2d$ steps each base has exactly as many
vertices as the final dimension, so both bases are simplices.

\section{The prismatoid with 19 vertices}\label{sec:prismatoid}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
% made by make_tables.py: build.read_start(certs/spark_prismatoid19.txt, 'spark19')
\begin{tabular}{rrrrrr@{\qquad}rrrrrr}
\toprule
 & $x_1$ & $x_2$ & $x_3$ & $x_4$ & $x_5$ &  & $x_1$ & $x_2$ & $x_3$ & $x_4$ & $x_5$ \\
\midrule
1 & $-156$ & $1288$ & $-605$ & $-748$ & $1$ & 11 & $1002$ & $1372$ & $2057$ & $-1475$ & $-1$ \\
2 & $407$ & $1452$ & $-108$ & $-1278$ & $1$ & 12 & $2443$ & $-1097$ & $1923$ & $-1732$ & $-1$ \\
3 & $74$ & $798$ & $658$ & $-163$ & $1$ & 13 & $-1859$ & $-313$ & $-735$ & $1526$ & $-1$ \\
4 & $1898$ & $1293$ & $-3680$ & $-579$ & $1$ & 14 & $2792$ & $-674$ & $2264$ & $-2166$ & $-1$ \\
5 & $-1423$ & $1937$ & $4626$ & $-542$ & $1$ & 15 & $-1485$ & $-2135$ & $-1436$ & $1934$ & $-1$ \\
6 & $-1059$ & $522$ & $4423$ & $-320$ & $1$ & 16 & $-902$ & $-2261$ & $-1591$ & $1698$ & $-1$ \\
7 & $-1415$ & $-2203$ & $846$ & $1113$ & $1$ & 17 & $-2103$ & $2499$ & $450$ & $690$ & $-1$ \\
8 & $671$ & $1074$ & $-1346$ & $-142$ & $1$ & 18 & $-1301$ & $-2765$ & $-1440$ & $2000$ & $-1$ \\
9 & $611$ & $994$ & $-2039$ & $-539$ & $1$ & 19 & $-139$ & $-2650$ & $-424$ & $993$ & $-1$ \\
10 & $2112$ & $1757$ & $-3953$ & $-653$ & $1$ &  &  &  &  &  &  \\
\bottomrule
\end{tabular}

\smallskip
\caption{The 19 vertices of the prismatoid $Q$. The base $Q^+$ is the convex
hull of the points 1 to 10, the base $Q^-$ that of the points 11 to 19.}
\label{tab:points19}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:prismatoid19}]
Each height class has affine dimension four, so its supporting hyperplane
cuts out a facet and the two classes together span dimension five. Every
facet contains five affinely independent input points. We enumerate all
such frames, keep the hyperplanes with all points on one side, and identify
each facet by the full set of input points on it. Intersections of facets
give all proper nonempty faces. The singleton faces account for every input
point, and counting faces by dimension gives $f(Q)=\NineteenfVector$. We join
two facets when their intersection has dimension three. This gives
$\NineteenRidges$ edges in the dual graph. Breadth-first search from the
positive base finds
\begin{center}
\small\NineteenFacetLayers
\end{center}
facets at the distances $0,1,\dots,6$, and it puts the negative base at
distance six (Section~\ref{sec:verification}).
\end{proof}

All \NineteenLateral{} \emph{lateral} facets of $Q$, those other than the
bases, are simplices. Classifying them
by their vertex counts in $Q^+$ and $Q^-$ gives
\NineteenTypeA{} of type $(4,1)$, \NineteenTypeB{} of type $(3,2)$,
\NineteenTypeC{} of type $(2,3)$ and \NineteenTypeD{} of type $(1,4)$. So the
bases are simplicial $4$-polytopes with $10$ and $9$ vertices and with
\NineteenTypeA{} and \NineteenTypeD{} facets.

\begin{remark}\label{rem:nineteen}
(a) Table~\ref{tab:points19} is the search output with each of the 76
horizontal coordinates rounded to the nearest multiple of $1/\NineteenGrid$
and multiplied by $\NineteenGrid$, and with one integer vector subtracted in
each base. The two translations interpolate affinely in the height $x_5$, so
this is a rounding followed by an invertible affine map. The search output
and the table have the same facets, as sets of vertex labels. Rounding the
search output to five decimal places also gives width
$\NineteenFiveDecimalsWidth$; four decimal places give width
$\NineteenFourDecimalsWidth$.
(b) Deleting any one vertex from Table~\ref{tab:points19} gives an 18-vertex
prismatoid of width $\NineteenDeletionWidth$.
\end{remark}

\section{The polytope of dimension 14}\label{sec:polytope}

Starting with $Q$ in the coordinates of Table~\ref{tab:points19}, we use
nine one-point suspensions followed, at each step, by a single-vertex
perturbation. We check the width of each resulting hull directly.
A step $(s,m,K)$ inserts a coordinate $z$ immediately before the height.
Row $s$ receives $z=-K$, and a copy of that row with $z=K$ is appended.
Row $m$ on the opposite base receives $z=1$. All other rows receive
$z=0$. Up to the scale of $z$, this is a suspension to $z=\pm1$ with a
perturbation of size $1/K$. Row numbers start at one. Table~\ref{tab:lifts} lists each step's
parameters and the resulting hull's computed facet count and width.

\begin{table}[ht]
\centering\small
% made by make_tables.py: build.py recipe 'spark19', judged by verify_polytope15.py
\begin{tabular}{rrrrl}
\toprule
dimension & vertices & facets & width & $(s,\ m,\ K)$ \\
\midrule
5 & 19 & 175 & 6 & start \\
6 & 20 & 320 & 7 & $(18,\ 1,\ 64)$ \\
7 & 21 & 548 & 8 & $(10,\ 15,\ 4096)$ \\
8 & 22 & 951 & 9 & $(12,\ 6,\ 512)$ \\
9 & 23 & 1{,}654 & 10 & $(9,\ 13,\ 4096)$ \\
10 & 24 & 2{,}852 & 11 & $(17,\ 3,\ 512)$ \\
11 & 25 & 5{,}310 & 12 & $(4,\ 19,\ 512)$ \\
12 & 26 & 9{,}332 & 13 & $(14,\ 2,\ 64)$ \\
13 & 27 & 16{,}088 & 14 & $(8,\ 11,\ 4096)$ \\
14 & 28 & 27{,}968 & 15 & $(16,\ 7,\ 4096)$ \\
\bottomrule
\end{tabular}

\smallskip
\caption{The nine lifting steps. The vertices are numbered as in
Table~\ref{tab:points19}; vertices that a step adds get the next number.}
\label{tab:lifts}
\end{table}

The final rows $p_1,\dots,p_{28}$ in Table~\ref{tab:polytope} are the
vertices of a simplicial 14-prismatoid $Q'$ with $\FourteenPrismatoidFacets$
facets and width $\FourteenDistance$. Its two bases have last coordinates $1$
and $-1$. For $Q'=\operatorname{conv}\{p_i\}$ the polar inequalities are
exactly $p_i\cdot y\le1$, since a linear functional on a convex hull takes
its maximum at an input point. The following proof also checks that the
origin is interior to $Q'$.

\begin{proof}[Proof of Theorem~\ref{thm:polytope}]
\emph{Dimension and boundedness.} The strict inequalities at the origin
give $P$ nonempty interior in $\mathbb R^{14}$. Exact elimination finds
that the $14$ rows with last coordinate $1$ are linearly independent, and
so are the $14$ rows with last coordinate $-1$. The file of the
inequalities lists positive integers $w_i$ with $\sum_i w_i p_i=0$
(Section~\ref{sec:verification}). Normalizing these weights puts $0$ in
$Q'$. As $0\in Q'$, the row rank makes $Q'$ full-dimensional. If $0$ lay on its boundary, a nonzero
supporting normal $u$ there would satisfy $p_i\cdot u\le0$ for all $i$.
The positive dependence forces every $p_i\cdot u=0$, contradicting the
rank. Hence $Q'$ contains a ball about $0$, and its polar $P$ is bounded.

\emph{Facets.} At $e_{14}$ precisely the 14 positive-height rows are
tight, and at $-e_{14}$ precisely the 14 negative-height rows are tight.
Each set of tight normals is independent. At either point the slacks
$1-p_i\cdot y$ of its tight rows form local affine coordinates, in which
the feasible region near the point is a nonnegative orthant. Thus the
point is a vertex and each coordinate hyperplane gives a distinct incident
facet. The two sets of rows are strict at opposite vertices. Together
they give 28 different facets, and the defining system has only 28 rows.

\emph{Graph and distance.} The same slack coordinates give all the edges
at a vertex with 14 independent tight rows. Each edge increases just one
of the 14 slacks from zero. Along that ray the edge ends at the first
inactive inequality to become tight. The exact ratio test checks that an
endpoint exists and that its entering row is unique. The entering normal
has nonzero component along the ray, so replacing the released row
preserves independence. The other inactive rows stay strict. Starting at
$e_{14}$, this argument applies inductively to every vertex reached.

Breadth-first search visits each set of tight rows once. Such a set
determines a unique point. Since every edge at each reached vertex is
explored and the graph of a polytope is connected, the $\FourteenVertices$
vertices reached are all the vertices of $P$. Each is incident with exactly
14 facets, so every vertex is simple and $P$ is simple. Each has degree 14,
giving $14\,\lvert V(P)\rvert/2=\FourteenEdges$ edges. The successive layer
sizes from $e_{14}$ are
\begin{center}
\small\FourteenLayers.
\end{center}
The last layer consists of $-e_{14}$ alone, at distance $\FourteenDistance$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:diameter}]
By the proof of Theorem~\ref{thm:polytope}, the vertices of $P$ correspond
to the $\FourteenVertices$ sets of $14$ tight rows found there, and two
vertices are adjacent exactly when they have $13$ tight rows in common.
Breadth-first search from every vertex gives the distance between each of
the $\FourteenPairs$ pairs. No distance is larger than
$\FourteenDiameter$. Exactly two pairs are at distance
$\FourteenDiameter$, namely those of the statement, and
$\FourteenPairsAtDistanceFourteen$ pairs are at distance $14$
(Section~\ref{sec:verification}).
\end{proof}

\begin{remark}\label{rem:walks}
The tight rows at $-e_{14}$ and at $e_{14}$ are complementary, and an edge
exchanges one tight row. So a walk of $14$ edges from $-e_{14}$ to $e_{14}$
would increase the number of tight rows shared with $e_{14}$ by one at
every edge. Starting at $-e_{14}$ and allowing only steps that increase
this number, we reach
\begin{center}
\small\FourteenGainLevels
\end{center}
vertices after $0,1,\dots,\FourteenGainLast$ edges and no vertex after
$\FourteenGainEnd$ edges (Section~\ref{sec:verification}). So the poles are
more than $14$ edges apart. As $P$ is simple, this lower bound needs the
edges at these $\FourteenGainVertices$ vertices only. A walk of
$\FourteenDistance$ edges from $-e_{14}$ to $e_{14}$ exchanges the rows
(leave, enter)
\begin{center}
\small\FourteenWalk.
\end{center}
Its edge~\FourteenWalkIdleEdge{} exchanges row~\FourteenWalkIdleLeave{} for
row~\FourteenWalkIdleEnter, two rows tight at $e_{14}$. Every
other edge increases the number shared with $e_{14}$ by one.
\end{remark}

A second sequence of nine lifts starts from the search output rounded
to five decimal places. After an affine change of coordinates, the polar
of the resulting prismatoid is another
simple 14-polytope with 28 facets
(\texttt{certs/polytope14\_second\_facets.txt}). It has
$\FourteenSecondVertices$ vertices, its integer coefficients have absolute
value at most $\FourteenSecondMaxCoefficient$, and its vertices $e_{14}$ and
$-e_{14}$ are at distance 15. They are the unique pair attaining its diameter of 15.

\section{The prismatoid with 20 vertices}\label{sec:twenty}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
% made by make_tables.py from certs/prismatoid20.txt
\begin{tabular}{rrrrrr@{\qquad}rrrrrr}
\toprule
 & $x_1$ & $x_2$ & $x_3$ & $x_4$ & $x_5$ &  & $x_1$ & $x_2$ & $x_3$ & $x_4$ & $x_5$ \\
\midrule
1 & $0.0979$ & $-0.1440$ & $-1.4891$ & $-0.0300$ & $1$ & 11 & $-0.1550$ & $0.8880$ & $0.3191$ & $0.1859$ & $-1$ \\
2 & $0.1408$ & $0.0273$ & $0.2086$ & $0.3752$ & $1$ & 12 & $0.5152$ & $-0.1393$ & $-0.2658$ & $-0.1260$ & $-1$ \\
3 & $0.1135$ & $-0.0868$ & $-0.1412$ & $-0.9556$ & $1$ & 13 & $0.3457$ & $-1.8411$ & $0.3472$ & $-0.3512$ & $-1$ \\
4 & $0.1295$ & $0.0946$ & $0.1188$ & $0.3908$ & $1$ & 14 & $0.4275$ & $0.5609$ & $-0.3511$ & $-0.0169$ & $-1$ \\
5 & $-0.2031$ & $0.2182$ & $0.4820$ & $-0.4924$ & $1$ & 15 & $-0.4434$ & $0.5371$ & $0.2437$ & $0.1982$ & $-1$ \\
6 & $-0.0042$ & $0.0994$ & $0.9333$ & $0.3815$ & $1$ & 16 & $-0.0040$ & $-1.1009$ & $0.0398$ & $-0.1532$ & $-1$ \\
7 & $0.0622$ & $-0.1858$ & $-1.4509$ & $0.3417$ & $1$ & 17 & $-0.3807$ & $0.9310$ & $0.5584$ & $0.2358$ & $-1$ \\
8 & $0.1520$ & $-0.2906$ & $-0.0398$ & $-0.8737$ & $1$ & 18 & $-0.3561$ & $-0.2062$ & $-0.2527$ & $0.0523$ & $-1$ \\
9 & $0.1300$ & $-0.0188$ & $-0.5112$ & $0.3770$ & $1$ & 19 & $-0.3556$ & $-0.1855$ & $-0.2623$ & $0.0351$ & $-1$ \\
10 & $-0.3244$ & $0.1726$ & $1.1275$ & $0.1722$ & $1$ & 20 & $0.4161$ & $0.5445$ & $-0.3645$ & $-0.0634$ & $-1$ \\
\bottomrule
\end{tabular}

\smallskip
\caption{The 20 vertices of the prismatoid $\Qtw$. The base $\Qtw^+$ is the
convex hull of the points 1 to 10, the base $\Qtw^-$ that of the points 11
to 20.}
\label{tab:points20}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:prismatoid20}]
The computations in the proof of Theorem~\ref{thm:prismatoid19}, applied to
the points of Table~\ref{tab:points20}, give $f(\Qtw)=\TwentyfVector$,
$\TwentyRidges$ edges in the dual graph and distance six between the bases.
\end{proof}

The \TwentyLateral{} lateral facets of $\Qtw$ are simplices, with \TwentyTypeA{} of type $(4,1)$, \TwentyTypeB{} of type $(3,2)$, \TwentyTypeC{}
of type $(2,3)$ and \TwentyTypeD{} of type $(1,4)$. So the bases are simplicial
$4$-polytopes with $10$ vertices and with \TwentyTypeA{} and \TwentyTypeD{} facets.

\begin{remark}\label{rem:twenty}
(a) Rounding the four horizontal coordinates of the original search output
to four decimal places gives Table~\ref{tab:points20}. Rounding that same
output to three decimal places gives width $\TwentyThreeDecimalsWidth$.
(b) Deleting any one vertex from Table~\ref{tab:points20} gives a
19-vertex prismatoid of width $\TwentyDeletionWidth$. In particular, $Q$ does
not arise from $\Qtw$ by the deletion of a vertex.
(c) A second 20-vertex prismatoid of width six has $f$-vector
$\TwentySecondfVector$. Its facet count differs from that of $\Qtw$, so the two
face lattices are not isomorphic.
\end{remark}

\medskip\noindent\textbf{The polytope of dimension 15.} We lift $\Qtw$
ten times by steps of the form of Section~\ref{sec:polytope}, after the
following normalization of Table~\ref{tab:points20}. For each horizontal
coordinate, multiply by the least common multiple of its denominators
($\TwentyScale$ for each). In
each base subtract $\lfloor(\min+\max)/2\rfloor$, with the extrema taken
over that scaled coordinate in the base. The two offsets interpolate affinely
in the height $x_5$, so together with the positive scalings these changes
give an invertible affine map. Table~\ref{tab:lifts20} lists each step's
parameters and the resulting hull's computed facet count and width.

\begin{table}[ht]
\centering\small
% made by make_tables.py: build.py recipe 'primary', judged by verify_polytope15.py
\begin{tabular}{rrrrl}
\toprule
dimension & vertices & facets & width & $(s,\ m,\ K)$ \\
\midrule
5 & 20 & 190 & 6 & start \\
6 & 21 & 349 & 7 & $(16,\ 9,\ 4096)$ \\
7 & 22 & 640 & 8 & $(4,\ 18,\ 4096)$ \\
8 & 23 & 1{,}187 & 9 & $(20,\ 6,\ 256)$ \\
9 & 24 & 2{,}204 & 10 & $(2,\ 19,\ 4096)$ \\
10 & 25 & 3{,}837 & 11 & $(13,\ 8,\ 256)$ \\
11 & 26 & 6{,}338 & 12 & $(7,\ 17,\ 256)$ \\
12 & 27 & 10{,}968 & 13 & $(11,\ 10,\ 256)$ \\
13 & 28 & 18{,}208 & 14 & $(3,\ 12,\ 4096)$ \\
14 & 29 & 30{,}208 & 15 & $(15,\ 1,\ 256)$ \\
15 & 30 & 49{,}056 & 16 & $(5,\ 14,\ 4096)$ \\
\bottomrule
\end{tabular}

\smallskip
\caption{The ten lifting steps for $\Qtw$. The vertices are numbered as in
Table~\ref{tab:points20}; vertices that a step adds get the next number.}
\label{tab:lifts20}
\end{table}

The final rows $q_1,\dots,q_{30}$ in Table~\ref{tab:polytope15} are the
vertices of a simplicial 15-prismatoid with $\FifteenPrismatoidFacets$
facets and width $\FifteenDistance$, and $\Pfif$ is its polar.

\begin{proof}[Proof of Theorem~\ref{thm:polytope15}]
The computations in the proofs of Theorem~\ref{thm:polytope} and
Proposition~\ref{prop:diameter}, applied to the rows of
Table~\ref{tab:polytope15}, give $\FifteenVertices$ vertices, each incident
with exactly $15$ facets, and $15\cdot\FifteenVertices/2=\FifteenEdges$
edges. The successive layer sizes from $e_{15}$ are
\begin{center}
\small\FifteenLayers.
\end{center}
The last layer consists of $-e_{15}$ alone, at distance $\FifteenDistance$.
Among the $\FifteenPairs$ unordered pairs of distinct vertices, this is the only pair
at distance $\FifteenDiameter$, and no distance is larger. As in
Remark~\ref{rem:walks}, walks from $-e_{15}$ that increase the number of tight rows shared
with $e_{15}$ at every edge have at most $\FifteenGainLast$ edges.
\end{proof}

The coordinates of $\Qtw$ and the inequalities for $\Pfif$ appeared in the
\href{https://github.com/valenvenk/solved-problems/tree/fd043e302d1e8742900bd24dfad5c7e69a4d0007/preprints/A-counterexample-to-the-Hirsch-conjecture-in-dimension-15-November-27-2026}{first edition of this paper} on 27~November 2026. A Lean proof of
the pole distance using a compiler-assisted table check followed the same day.

\section{The incidence patterns of the two prismatoids}\label{sec:patterns}

A sufficient condition of Matschke, Santos and Weibel concerns
transversal pairs of geodesic normal maps on $S^3$. A directed arrow goes from a
facet of one map to a facet of the other if a vertex of the first lies
in the interior of the second. This is the \emph{incidence pattern}. Absence
of directed two-cycles in the subgraph induced by facets containing vertices
of the other map, the \emph{reduced} incidence pattern, implies width greater
than three for the pair of maps and hence greater than five for the
prismatoid~\cite[Lemma~1.2, Definition~2.2 and Proposition~2.3]{msw}.

Simplicial lateral facets imply the required transversality. Let $U,V$
be faces of the two bases, of dimensions $r,s$, whose closed spherical
normal cells meet. A common horizontal normal, with its height coefficient
chosen to tie the two supporting levels, exposes a proper face containing
$U$ and $V$. That face lies in a lateral simplex facet. Hence
$E=\operatorname{conv}(U\cup V)$ is a simplex face of dimension $r+s+1$.
Projection onto the horizontal coordinates identifies the normal cone of
$E$ with the intersection of the two base normal cones: for each horizontal
normal in the intersection, tying one point of $U$ with one of $V$ uniquely
determines the height coefficient. The intersection of the spherical cells
therefore has dimension $5-(r+s+1)-1=3-r-s$. The cells themselves have
dimensions $3-r$ and $3-s$, as required by~\cite[Section~2.1]{msw}.

Facets of a base's normal map correspond to base vertices, and vertices
of the map to base facets. Each facet $F$ of one base lies in exactly one lateral facet, which has
one more vertex $\varphi(F)$ in the other base~\cite[Proposition~2.4]{drums}.
The vertex of the map given by
$F$ lies in the interior of the cell of $\varphi(F)$. So there is an arrow
from the cell of a vertex $p$ of $Q^+$ to the cell of a vertex $q$ of $Q^-$
exactly when a lateral facet of type $(4,1)$ contains $p$ and $q$, and an
arrow from the cell of $q$ to the cell of $p$ exactly when a lateral facet of
type $(1,4)$ contains them. This is also the row-indexed description
of Criado and Santos~\cite[Definition~3.9]{criado-santos}.

\medskip\noindent\textbf{The prismatoid $Q$.} No two cells have arrows in both
directions. The reduced incidence pattern has
\NineteenPatternUpper{} upper and \NineteenPatternLower{} lower cells, those of
the rows \NineteenPatternUpperRows{} and of the rows \NineteenPatternLowerRows{}
of Table~\ref{tab:points19}, and \NineteenPatternArrows{} arrows. It is the
pattern that Matschke, Santos and Weibel describe for Santos's 48-vertex
prismatoid~\cite[Section~2.1]{msw}: the eight cells form four pairs $A$, $B$,
$C$, $D$, and the arrows are all those from $A$ to $B$, from $B$ to $C$, from
$C$ to $D$ and from $D$ to $A$. A reduced incidence pattern without directed
two-cycles has at least eight cells: its minimum out-degree is at least
two, so Proposition~2.4 of~\cite{msw} applies.

\medskip\noindent\textbf{The prismatoid $\Qtw$.} The reduced incidence pattern
has \TwentyPatternUpper{} cells of the map of $\Qtw^+$ and \TwentyPatternLower{}
cells of the map of $\Qtw^-$, and \TwentyPatternArrows{} arrows. The cells of the rows \TwentyTwoCycleUpper{}
and \TwentyTwoCycleLower{} of Table~\ref{tab:points20} have arrows in both
directions: for each of the \TwentyFacetTwoCycles{} facets
\TwentyTwoCycleUpperFacets{} of $\Qtw^+$, the lateral facet through it has row
\TwentyTwoCycleLower{} as its fifth vertex, and the lateral facet through the
facet $\{\TwentyTwoCycleLowerFacet\}$ of $\Qtw^-$ has row \TwentyTwoCycleUpper{}
as its fifth vertex. So the sufficient condition does not apply to $\Qtw$, and
Theorem~\ref{thm:prismatoid20} needs the width calculation.

Matschke, Santos and Weibel reported that the condition held for every
large-width example then known to them in the 3-sphere~\cite[Section~2.1]{msw}.
Criado and Santos later gave topological examples with
two-cycles~\cite[Remark~3.11]{criado-santos}. For convex examples, \'Swirszcz et al.\
report that none of their sample of 100 width-six constructions satisfied
the no-two-cycle criterion~\cite[Section~4.1.1]{hopper}.

Remark~2.6 of the arXiv version of Davies et al.~\cite{drums} states an
equivalence for a graph on \emph{base facets}. An upper facet $F$ and a
lower facet $G$ form a two-cycle there exactly when $q=\varphi(F)\in G$
and $p=\varphi(G)\in F$. These are precisely the witnesses for a two-cycle
on the cells of $p,q$ in the normal maps. In $\Qtw$ the three displayed
facet pairs witness the same cell two-cycle. Its width is six, so the
implication from width at least $d+1$ to absence of two-cycles fails already
for a convex 5-prismatoid with simplicial lateral facets. The sufficient
direction of Proposition~2.3 of~\cite{msw} applies as stated.
Proposition~\ref{prop:links} below says what a path of length five needs
beyond a two-cycle.

\section{Verification}\label{sec:verification}

\noindent\textbf{Where the files are.}
\ifdefstring{\FourteenPublicTree}{https://github.com/valenvenk/solved-problems}
  {The \href{https://github.com/valenvenk/solved-problems}{public repository}
   holds the edition of 27~November 2026. Publication of the dimension-14 files is pending
   (\FourteenPublicCommit{}, \FourteenPublicDate).}
  {The first dimension-14 verification files appeared in the
   \href{\FourteenPublicTree}{result folder at commit \FourteenPublicCommit}
   (\FourteenPublicDate).}
In the result folder, \texttt{certs/} holds the points and inequalities as
plain text, \texttt{verify/} the checkers, \texttt{lean/} the Lean project,
\texttt{search/} the lifting program and the two programs for
Proposition~\ref{prop:links}, and \texttt{sources/} the published examples
with 24, 25, 28 and 48 vertices.

The certificates, checkers and Lean proofs that this paper describes are in the
\href{https://github.com/valenvenk/solved-problems/tree/3f08bf673175f8b8c99de0d647678e62ed915da6/preprints/A-counterexample-to-the-Hirsch-conjecture-in-dimension-14-November-28-2026}{result folder at commit \texttt{3f08bf6}}
(28~November 2026).\footnote{{\raggedright\url{https://github.com/valenvenk/solved-problems/tree/3f08bf673175f8b8c99de0d647678e62ed915da6/preprints/A-counterexample-to-the-Hirsch-conjecture-in-dimension-14-November-28-2026}\par}}
The
\href{https://github.com/valenvenk/solved-problems/tree/main/preprints/A-counterexample-to-the-Hirsch-conjecture-in-dimension-14-November-28-2026}{current edition}
has the PDF of this version and its sources. The script \texttt{build/make\_tables.py}
reruns the checkers and regenerates
Tables~\ref{tab:points19}--\ref{tab:polytope15} and the computed numbers of
Sections~\ref{sec:prismatoid} to~\ref{sec:verification}, including those of
Remarks~\ref{rem:nineteen} and~\ref{rem:twenty}.

\medskip\noindent\textbf{How to repeat the checks.} The checkers need
Python~3.10 or newer, use only its standard library, and compute with exact
integers and rationals. For example, in the result folder:

\begin{samepage}\footnotesize\raggedright\frenchspacing
% made by make_tables.py: the block of commands.tex for the command shown in the text
\cmd{python3 verify/check\_diameter.py certs/polytope14\_facets.txt}
\out{vertices 27968, each on exactly 14 of the hyperplanes; edges 195776}
\out{pairs of different vertices: 391090528}
\out{diameter 15, attained by 2 pairs}
\out{walks from -e\_d increasing tight-row overlap with e\_d at each edge reach 1 14 104 446 1267 2448 3520 3808 0 vertices after 0, 1, 2, ... edges}
\out{no walk of 14 edges joins e\_d and -e\_d}
\out{PASS}

\end{samepage}

\smallskip\noindent
Appendix~\ref{app:commands} lists the Python checks and the command to
build, audit and replay the Lean proofs.

\medskip\noindent\textbf{The prismatoids.} One program
(\texttt{verify\_prismatoid.py}) tests the supporting
hyperplanes spanned by five affinely independent input points. A second
(\texttt{verify\_prismatoid\_b.py}) constructs the hull by incremental
insertion. A third (\texttt{verify\_prismatoid\_c.py}) constructs the common
refinement of the normal fans of the bases. Its rays correspond
to the lateral facets. The distance between the two sets of base-facet
normals in the spherical refinement, plus the two steps incident to the
bases, gives the width~\cite[Lemma~1.2]{msw}. For $Q$ all three computations
give \NineteenFacets{} facets and width $6$, and for $\Qtw$ they give
\TwentyFacets{} facets and width $6$. A fourth checker
(\texttt{spark\_check\_width.py}) intersects the
facets to enumerate all nonempty proper faces and obtains the displayed
$f$-vectors. The independent script \texttt{check\_patterns.py}
checks Section~\ref{sec:patterns} by enumerating the tetrahedral facets
of each base and maximizing their outward normals on the opposite base.

\medskip\noindent\textbf{The polytope.} Three checkers examine the explicit
polytope from its two descriptions.
\begin{enumerate}
\item The inequality checker (\texttt{check\_polar15.py}) uses the positive weights for boundedness and
enumerates the vertices and edges directly from the inequalities by the
pivots in the proof of Theorem~\ref{thm:polytope}.
\item An incremental hull algorithm (\texttt{verify\_polytope15.py}) enumerates the facets of the polar
prismatoid $Q'$ from its vertices, identifies ridges and measures the
distance between its bases.
\item A third program (\texttt{verify\_simplicial\_width.py}) starts at a base and proposes adjacent simplex facets.
For every candidate $F$ it checks affine independence of $F$ together with
a reference point $r$ outside it, solves for affine coordinates in this
frame and checks the solution by multiplication. The coordinate of $r$ is
strictly positive at every input point outside $F$, so $F$ is a supporting
simplex facet. Each of its ridges lies in two listed facets. Since a ridge
has just two incident facets and the dual graph is connected, the nonempty
list is complete. The program also checks the two parallel bases and their
distance in this graph.
\end{enumerate}

A fourth program, \texttt{check\_diameter.py}, computes the distance
between every pair of vertices for Proposition~\ref{prop:diameter} and
Theorem~\ref{thm:polytope15}. It starts from the inequalities and shares
no code with the other checkers. A search proposes a nonempty list of
tight-row sets. In exact integer arithmetic the program checks that each
set consists of $d$ independent rows whose common point satisfies all
other inequalities strictly. Each subset of $d-1$ tight rows belongs to
exactly two listed sets. At each listed vertex, the segments to these
neighbours therefore follow all $d$ edge directions, and each ends at
a listed vertex. For any linear functional, choose a listed vertex
maximizing it over the list. The functional is nonincreasing on all $d$
directions there, which generate the feasible cone in slack coordinates.
Thus it is maximized over the feasible region at that vertex. By
separation, the region equals the convex hull of the list, so it is
bounded and all its vertices have been found. A breadth-first search
tracks every source separately with bit sets and counts each unordered
pair at its first distance. The numbers of vertices and edges and the layer sizes
from $e_d$ agree with those of the inequality checker of item~(1). The
program also prints the counts of Remark~\ref{rem:walks}. For its lower
bound alone, \texttt{check\_pole\_walks.py} follows only edges that increase
the number of tight rows shared with the far pole.

\medskip\noindent\textbf{Formal verification.}
Allamigeon, Canu and Strub previously verified bounded counterexamples of
dimensions 20 and 23 in Coq~\cite{acs}. For the two polytopes in
Appendix~A, Lean proves that the printed inequalities are irredundant and
define bounded simple polytopes. In dimension $14$ it counts $28$ facets,
$\FourteenVertices$ vertices and $\FourteenEdges$ edges. The poles are
$\FourteenDistance$ edges apart, the diameter is $\FourteenDiameter$,
and exactly two unordered pairs attain it, the poles and the pair specified
in Proposition~\ref{prop:diameter}. In dimension $15$ it counts $30$ facets,
$\FifteenVertices$ vertices and $\FifteenEdges$ edges. The poles are the
unique pair at the diameter of $\FifteenDiameter$.

For the two starting hulls, Lean counts $19$ vertices and $\NineteenFacets$
facets, and $20$ vertices and $\TwentyFacets$ facets, respectively.
It proves that the width of each is six by exhibiting a walk of six ridge
crossings between the bases and ruling out every shorter walk. These are
component results for Theorems~\ref{thm:prismatoid19} and~\ref{thm:prismatoid20}.
Neither theorem is stated in full as a single Lean declaration. The kernel replays the proofs. Their only permitted axioms
are propositional extensionality, classical choice and quotient soundness.
The program \texttt{verify/check\_lean\_data.py} checks that the matrices,
points and rows in the Lean sources are those of the certificates and of
Proposition~\ref{prop:diameter}.
The Lean proofs omit, in particular, the lifts connecting the prismatoids to the polytopes,
Santos's strong $d$-step theorem, Proposition~\ref{prop:links}, the assertion
that every lateral facet of $\Qtw$ is a simplex, and the rounding and
deletion experiments.

\section{How the examples were found, and what did not work}\label{sec:search}

Section~\ref{sec:verification} checks the examples from their coordinates.
Appendix~\ref{app:commands} also gives commands to test
Proposition~\ref{prop:links} on examples and to check the six-dimensional
prismatoid described below.

\medskip\noindent\textbf{The search.} In a 5-prismatoid with simplicial
lateral facets, a path of length five between the bases passes through
lateral facets of types $(4,1),(3,2),(2,3),(1,4)$ in that order: the first
and last types are forced, and adjacent lateral facets exchange one vertex.
So no path is shorter than five, and the width is at least six exactly
when no path has length five.
The number of five-step paths between the bases is the \emph{energy}.
The search estimates it in floating point from the two base normal fans
and keeps configurations of estimated energy zero. It tries inserting one
or two vertices, moving vertices at random and deleting vertices while the
estimated energy stays zero.

\medskip\noindent\textbf{Twenty vertices.} Starting from the 28-vertex
coordinates of~\cite[Corollary~2.9]{msw}, the search reached 20 vertices.
Runs from the 24-vertex example of~\cite{hopper} found no smaller
width-six prismatoid.
For each of our two 20-vertex inputs the minimum energy after a single
deletion is $\TwentyDeletionMinPaths$. Starting with row~8 removed from
Table~\ref{tab:points20}, four walks at 19 vertices tested about
$1.25\cdot10^8$ proposals in total, and none reported an energy below $4$.

\medskip\noindent\textbf{Nineteen vertices.} The prismatoid $Q$ came from a
new descent with the same program, started from Santos's 48-vertex
prismatoid~\cite{santos} after each horizontal coordinate was moved by
Gaussian noise of standard deviation $0.18$. For $Q$ the minimum energy
after a single deletion is again $\NineteenDeletionMinPaths$, for the rows
\NineteenDeletionMinRows{} of Table~\ref{tab:points19}.

For a $d$-prismatoid with simplicial lateral facets, Criado and Santos
observed that a path of length $d$ between the bases requires an edge
whose star contains facets incident to both bases~\cite[Proposition~3.8]{criado-santos}.
In dimension five we count these paths for each such edge. Orient paths from the
positive base to the negative base. A vertex in the positive base is
\emph{positive} and a vertex in the negative base is \emph{negative}.

\begin{proposition}\label{prop:links}
Let $R$ be a $5$-prismatoid whose lateral facets are simplices.
\begin{enumerate}
\item For every path of length five between the bases in the dual graph,
there is exactly one edge $pq$ of $R$ contained in all four intermediate
facets, with $p$ positive and $q$ negative.
\item For any edge $pq$ joining the two bases, with $p$ positive, its
link is a triangulated $2$-sphere. Call a triangle
of it \emph{pure} if its vertices all have the same sign and \emph{mixed}
otherwise. The paths of length five whose intermediate facets contain $pq$
are in bijection with the
pairs of adjacent mixed triangles $A$, $B$ of the link such that $A$ has two
positive vertices and shares an edge with a pure positive triangle, and $B$
has two negative vertices and shares an edge with a pure negative triangle.
\item Call an edge of the link a \emph{type change} if it lies in a mixed
triangle with two positive vertices and in a mixed triangle with two
negative vertices. The number of type changes of a link is even, and it is
not two.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $R^+,X_1,X_2,X_3,X_4,R^-$ be such a path. As in the paragraph on
the search above, $X_i$ has $5-i$ positive vertices. From $X_i$ to $X_{i+1}$
the facet loses one positive vertex and gains one negative vertex, so it
keeps all its negative vertices. Hence the negative vertex $q$ of $X_1$ lies
in $X_2$, $X_3$ and $X_4$. In the other direction the facet keeps all its
positive vertices, so the positive vertex $p$ of $X_4$ lies in $X_3$, $X_2$
and $X_1$. These are the only vertices common to $X_1$ and $X_4$.
They span an edge of the simplex $X_1$, hence an edge of $R$.

(2) The link is the boundary of the three-dimensional face figure at $pq$.
Every facet containing $pq$ is lateral and hence a simplex. Removing $p,q$
from its vertex set gives a link triangle, with one fewer positive vertex.
Two such facets share a ridge exactly when their triangles share an edge.
Thus a path gives successive triangles of types $+++$, $++-$, $+--$, $---$.
Conversely, given the middle pair in (2), the only edge the $++-$
triangle can share with a pure positive triangle is its positive edge.
This edge has exactly one other incident triangle. The negative edge of
the $+--$ triangle likewise determines its pure neighbour. Adjoining
$p,q$ recovers the four facets. The first meets $R^+$ and the last meets
$R^-$ in a tetrahedral ridge, so the pair gives exactly one path.

(3) Join mixed triangles across edges with opposite-coloured endpoints.
Each mixed triangle has two such edges, each with one other incident
triangle. Its two neighbours are distinct since two different triangles
cannot share two edges. This graph is a disjoint union of cycles. Each
change switches the triangle type, so each cycle has an even number of
changes. If a cycle had exactly two, it would have one run of each type.
The $++-$ triangles in their run retain the same negative vertex $c$
at every step: two consecutive ones share an edge with a negative
endpoint. Likewise the $+--$ triangles retain the same positive
vertex $d$. Both transition edges would then have endpoints $c,d$.
There is only one such edge in a simplicial complex, while the two
transitions cross distinct edges of the cycle. This excludes two on each
cycle and therefore on the whole link.
\end{proof}

Thus a link has zero type changes or an even number at least four.
Only changes whose two mixed triangles have the pure neighbours in
part~(2) contribute paths, so a link can contribute fewer paths than it
has type changes: with row~1 removed from Table~\ref{tab:points20}, the link
of the edge between rows~7 and~11 has four type changes and one path. So
the proposition does not by itself explain the minimum of four. For each
deletion that leaves energy four (rows~8, 19 and~20 of
Table~\ref{tab:points20}, rows~8 and~20 of the second 20-vertex example, and
the rows \NineteenDeletionMinRows{} of Table~\ref{tab:points19}), the four
paths come from all four type changes of a single link. For $Q$, both
20-vertex inputs and their 59 single deletions, \texttt{search/links\_exact.py}
compares the facet-graph path count with the sum over links in exact
arithmetic. On 411 configurations \texttt{search/check\_links.py}
compares both exact counts with a third, the number of five-step walks
from the positive base to the negative base in the facet graph. It tests the two
20-vertex inputs with their single deletions, 240 random deletions of two
to five rows, and the examples with 24, 25, 28 and 48
vertices~\cite{hopper,msw,santos} with their single deletions. Where a
lateral facet is not a simplex, it first moves each horizontal coordinate
by at most $10^{-9}$. The counts agree in every case, and every link
tested satisfies part~(3).

A directed two-cycle in the incidence pattern of
Section~\ref{sec:patterns} gives a pure positive and a pure negative triangle
in the link of one edge $pq$. By part~(2) a path of length five through that
edge needs adjacent mixed triangles of opposite types, each adjacent to
a pure triangle of its majority sign. In the link of the edge between
rows \TwentyTwoCycleUpper{} and \TwentyTwoCycleLower{} of $\Qtw$, every
adjacent pair of opposite mixed types lacks at least one required pure neighbour.

\medskip\noindent\textbf{Dimension 6.} A 6-prismatoid of width seven with
19 vertices would yield a counterexample in dimension 13. A search from a
perturbed lift of $\Qtw$ gave a 21-vertex example of width seven
(\texttt{certs/prismatoid21\_dim6.txt}, coordinates with six decimals). A
descent from a perturbed, lifted and repaired copy of the 28-vertex
example of~\cite{msw} also reached 21 vertices. Those searches found
no smaller width-seven example and give no lower bound for the method. The
first lift of $Q$ in Table~\ref{tab:lifts} has 20 vertices and width seven.

\section{Questions}

\begin{enumerate}
\item What is the smallest number of vertices of a 5-prismatoid of width 6?
It is between 12 and 19 inclusive.
\item What is the smallest dimension of a bounded counterexample to the
Hirsch bound? It lies between 4 and 14 inclusive. In dimension four the
question for unrestricted facet count remains open~\cite{epoch}. A
counterexample yields one in every higher dimension by taking products
with a segment. Each product adds one to the dimension, two to the number
of facets, and one to the diameter.
\item Is there a $d$-prismatoid with $n$ vertices and width larger than $d$
with $n-d<14$? By Theorem~\ref{thm:dstep} it would give a counterexample of
dimension $n-d$. It needs $d\ge5$: prismatoids of dimension at most four
have width at most their dimension~\cite{sst},~\cite[Section~1]{msw}.
\end{enumerate}

% The bibliography as BibTeX wrote it from references.bib with the style amsplain. Hexagon takes only
% .tex files. The next line sets the labels as \bibliographystyle{amsplain} does in amsart.
\makeatletter\def\@biblabel#1{\@defaultbiblabelstyle{#1}}\def\bibsetup{}\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\clearpage
\appendix
\section{The inequalities of the two polytopes}

\begin{table}[ht]
\centering\scriptsize
\setlength{\tabcolsep}{3pt}
% made by make_tables.py from certs/polytope14_facets.txt
\begin{tabular}{r|rrrrrrrrrrrrrr}
\toprule
$i$ & $p_{i,1}$ & $p_{i,2}$ & $p_{i,3}$ & $p_{i,4}$ & $p_{i,5}$ & $p_{i,6}$ & $p_{i,7}$ & $p_{i,8}$ & $p_{i,9}$ & $p_{i,10}$ & $p_{i,11}$ & $p_{i,12}$ & $p_{i,13}$ & $p_{i,14}$ \\
\midrule
1 & $-156$ & $1288$ & $-605$ & $-748$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
2 & $407$ & $1452$ & $-108$ & $-1278$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $1$ \\
3 & $74$ & $798$ & $658$ & $-163$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
4 & $1898$ & $1293$ & $-3680$ & $-579$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-512$ & $0$ & $0$ & $0$ & $1$ \\
5 & $-1423$ & $1937$ & $4626$ & $-542$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
6 & $-1059$ & $522$ & $4423$ & $-320$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
7 & $-1415$ & $-2203$ & $846$ & $1113$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $1$ \\
8 & $671$ & $1074$ & $-1346$ & $-142$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-4096$ & $0$ & $1$ \\
9 & $611$ & $994$ & $-2039$ & $-539$ & $0$ & $0$ & $0$ & $-4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
10 & $2112$ & $1757$ & $-3953$ & $-653$ & $0$ & $-4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
11 & $1002$ & $1372$ & $2057$ & $-1475$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $-1$ \\
12 & $2443$ & $-1097$ & $1923$ & $-1732$ & $0$ & $0$ & $-512$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
13 & $-1859$ & $-313$ & $-735$ & $1526$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
14 & $2792$ & $-674$ & $2264$ & $-2166$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-64$ & $0$ & $0$ & $-1$ \\
15 & $-1485$ & $-2135$ & $-1436$ & $1934$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
16 & $-902$ & $-2261$ & $-1591$ & $1698$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-4096$ & $-1$ \\
17 & $-2103$ & $2499$ & $450$ & $690$ & $0$ & $0$ & $0$ & $0$ & $-512$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
18 & $-1301$ & $-2765$ & $-1440$ & $2000$ & $-64$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
19 & $-139$ & $-2650$ & $-424$ & $993$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $-1$ \\
20 & $-1301$ & $-2765$ & $-1440$ & $2000$ & $64$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
21 & $2112$ & $1757$ & $-3953$ & $-653$ & $0$ & $4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
22 & $2443$ & $-1097$ & $1923$ & $-1732$ & $0$ & $0$ & $512$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
23 & $611$ & $994$ & $-2039$ & $-539$ & $0$ & $0$ & $0$ & $4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
24 & $-2103$ & $2499$ & $450$ & $690$ & $0$ & $0$ & $0$ & $0$ & $512$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
25 & $1898$ & $1293$ & $-3680$ & $-579$ & $0$ & $0$ & $0$ & $0$ & $0$ & $512$ & $0$ & $0$ & $0$ & $1$ \\
26 & $2792$ & $-674$ & $2264$ & $-2166$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $64$ & $0$ & $0$ & $-1$ \\
27 & $671$ & $1074$ & $-1346$ & $-142$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $4096$ & $0$ & $1$ \\
28 & $-902$ & $-2261$ & $-1591$ & $1698$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $4096$ & $-1$ \\
\bottomrule
\end{tabular}

\smallskip
\caption{The vectors $p_1,\dots,p_{28}$ of Theorem~\ref{thm:polytope}. They
are also the vertices of the prismatoid $Q'$ of dimension 14.}
\label{tab:polytope}
\end{table}

\clearpage
\begin{table}[ht]
\centering\tiny
\setlength{\tabcolsep}{2.2pt}
% made by make_tables.py from certs/polytope15_facets.txt
\begin{tabular}{r|rrrrrrrrrrrrrrr}
\toprule
$i$ & $q_{i,1}$ & $q_{i,2}$ & $q_{i,3}$ & $q_{i,4}$ & $q_{i,5}$ & $q_{i,6}$ & $q_{i,7}$ & $q_{i,8}$ & $q_{i,9}$ & $q_{i,10}$ & $q_{i,11}$ & $q_{i,12}$ & $q_{i,13}$ & $q_{i,14}$ & $q_{i,15}$ \\
\midrule
1 & $1841$ & $-1078$ & $-13083$ & $2524$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $1$ \\
2 & $2270$ & $635$ & $3894$ & $6576$ & $0$ & $0$ & $0$ & $-4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
3 & $1997$ & $-506$ & $396$ & $-6732$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-4096$ & $0$ & $0$ & $1$ \\
4 & $2157$ & $1308$ & $2996$ & $6732$ & $0$ & $-4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
5 & $-1169$ & $2544$ & $6628$ & $-2100$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-4096$ & $1$ \\
6 & $820$ & $1356$ & $11141$ & $6639$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
7 & $1484$ & $-1496$ & $-12701$ & $6241$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-256$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
8 & $2382$ & $-2544$ & $1410$ & $-5913$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
9 & $2162$ & $174$ & $-3304$ & $6594$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
10 & $-2382$ & $2088$ & $13083$ & $4546$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $1$ \\
11 & $-1909$ & $13431$ & $2222$ & $2436$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-256$ & $0$ & $0$ & $0$ & $-1$ \\
12 & $4793$ & $3158$ & $-3627$ & $-683$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $-1$ \\
13 & $3098$ & $-13860$ & $2503$ & $-2935$ & $0$ & $0$ & $0$ & $0$ & $-256$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
14 & $3916$ & $10160$ & $-4480$ & $408$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $-1$ \\
15 & $-4793$ & $9922$ & $1468$ & $2559$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-256$ & $0$ & $-1$ \\
16 & $-399$ & $-6458$ & $-571$ & $-955$ & $-4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
17 & $-4166$ & $13861$ & $4615$ & $2935$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
18 & $-3920$ & $2489$ & $-3496$ & $1100$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
19 & $-3915$ & $2696$ & $-3592$ & $928$ & $0$ & $0$ & $0$ & $1$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
20 & $3802$ & $9996$ & $-4614$ & $-57$ & $0$ & $0$ & $-256$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
21 & $-399$ & $-6458$ & $-571$ & $-955$ & $4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
22 & $2157$ & $1308$ & $2996$ & $6732$ & $0$ & $4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
23 & $3802$ & $9996$ & $-4614$ & $-57$ & $0$ & $0$ & $256$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
24 & $2270$ & $635$ & $3894$ & $6576$ & $0$ & $0$ & $0$ & $4096$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
25 & $3098$ & $-13860$ & $2503$ & $-2935$ & $0$ & $0$ & $0$ & $0$ & $256$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
26 & $1484$ & $-1496$ & $-12701$ & $6241$ & $0$ & $0$ & $0$ & $0$ & $0$ & $256$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
27 & $-1909$ & $13431$ & $2222$ & $2436$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $256$ & $0$ & $0$ & $0$ & $-1$ \\
28 & $1997$ & $-506$ & $396$ & $-6732$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $4096$ & $0$ & $0$ & $1$ \\
29 & $-4793$ & $9922$ & $1468$ & $2559$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $256$ & $0$ & $-1$ \\
30 & $-1169$ & $2544$ & $6628$ & $-2100$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $4096$ & $1$ \\
\bottomrule
\end{tabular}

\smallskip
\caption{The vectors $q_1,\dots,q_{30}$ of Theorem~\ref{thm:polytope15}. They
are also the vertices of a prismatoid of dimension 15.}
\label{tab:polytope15}
\end{table}

\section{Commands and expected output}\label{app:commands}

Run these Python commands from the result folder (Section~\ref{sec:verification}).
Each exits with code $0$. Selected output follows each command. Together
they take a few minutes.

{\footnotesize\raggedright\frenchspacing
% made by make_tables.py: each command was run in the folder that holds certs/ and verify/
\cmdhead{The prismatoid $Q$ (Table~\ref{tab:points19})}
\cmd{python3 verify/verify\_prismatoid.py certs/prismatoid19.txt 19}
\out{ACCEPT 19 vertices, 175 facets, width 6}
\cmd{python3 verify/verify\_prismatoid\_b.py --summary certs/prismatoid19.txt 19}
\out{ACCEPT 19 vertices, 175 facets, 455 ridges, width 6; facets at distance 0, 1, 2, ... from the upper base: 1 23 40 52 36 17 6}
\cmd{python3 verify/verify\_prismatoid\_c.py certs/prismatoid19.txt 19}
\out{ACCEPT 19 vertices (10+9), base facets 23+22, overlay 173 rays and 410 edges, fan distance 4, width 6}
\cmd{python3 verify/spark\_check\_width.py certs/prismatoid19.txt 19}
\out{PASS 19 vertices (10+9), f-vector [19, 147, 410, 455, 175], width 6}
\cmdhead{The search output behind Table~\ref{tab:points19}, and the same output with five decimals}
\cmd{python3 verify/verify\_prismatoid.py certs/spark\_prismatoid19.txt 19}
\out{ACCEPT 19 vertices, 175 facets, width 6}
\cmd{python3 verify/verify\_prismatoid.py certs/spark\_prismatoid19\_rounded.txt 19}
\out{ACCEPT 19 vertices, 175 facets, width 6}
\cmdhead{The prismatoid $Q_{20}$ (Table~\ref{tab:points20}), its search output, and the second prismatoid with 20 vertices}
\cmd{python3 verify/verify\_prismatoid.py certs/prismatoid20.txt 20}
\out{ACCEPT 20 vertices, 190 facets, width 6}
\cmd{python3 verify/verify\_prismatoid\_b.py --summary certs/prismatoid20.txt 20}
\out{ACCEPT 20 vertices, 190 facets, 495 ridges, width 6; facets at distance 0, 1, 2, ... from the upper base: 1 26 42 55 39 23 4}
\cmd{python3 verify/verify\_prismatoid\_c.py certs/prismatoid20.txt 20}
\out{ACCEPT 20 vertices (10+10), base facets 26+24, overlay 188 rays and 445 edges, fan distance 4, width 6}
\cmd{python3 verify/spark\_check\_width.py certs/prismatoid20.txt 20}
\out{PASS 20 vertices (10+10), f-vector [20, 159, 446, 495, 190], width 6}
\cmd{python3 verify/verify\_prismatoid.py certs/prismatoid20\_raw.txt 20}
\out{ACCEPT 20 vertices, 190 facets, width 6}
\cmd{python3 verify/spark\_check\_width.py certs/spark\_prismatoid20\_flex28-a.txt 20}
\out{PASS 20 vertices (10+10), f-vector [20, 161, 452, 501, 192], width 6}
\cmdhead{The incidence patterns (Section~\ref{sec:patterns})}
\cmd{python3 verify/check\_patterns.py}
\out{19 rows: 4 + 4 cells, 16 arrows, Santos pattern, no two-cycle}
\out{20 rows: 6 + 4 cells, 25 arrows, sole two-cycle (2, 13), three facet-pair witnesses}
\cmdhead{The polytope $P$ (Table~\ref{tab:polytope}): its inequalities, then the prismatoid $Q'$}
\cmd{python3 verify/check\_polar15.py --dimension 14 certs/polytope14\_facets.txt}
\out{POLAR 27968 vertices, distance 15}
\out{Active inequality exchanges (leave, enter), one-based: (1, 18) (2, 14) (3, 17) (4, 28) (5, 22) (6, 24) (8, 13) (7, 4) (9, 16) (10, 11) (4, 19) (23, 15) (25, 20) (27, 12) (21, 26)}
\cmd{python3 verify/check\_diameter.py certs/polytope14\_facets.txt}
\out{vertices 27968, each on exactly 14 of the hyperplanes; edges 195776}
\out{pairs of different vertices: 391090528}
\out{diameter 15, attained by 2 pairs}
\out{walks from -e\_d increasing tight-row overlap with e\_d at each edge reach 1 14 104 446 1267 2448 3520 3808 0 vertices after 0, 1, 2, ... edges}
\out{no walk of 14 edges joins e\_d and -e\_d}
\out{PASS}
\cmd{python3 verify/check\_pole\_walks.py --start minus certs/polytope14\_facets.txt}
\out{from -e\_d: 1 14 104 446 1267 2448 3520 3808 0}
\cmd{python3 verify/verify\_polytope15.py --dimension 14 certs/polytope14.txt}
\out{ACCEPT dimension 14, 28 vertices, 27968 facets, width 15}
\cmd{python3 verify/verify\_simplicial\_width.py certs/polytope14.txt 15}
\out{ACCEPT dimension 14, 28 vertices, 27968 facets (all simplices), 195776 ridges, width 15}
\cmdhead{The second polytope of dimension 14 (end of Section~\ref{sec:polytope})}
\cmd{python3 verify/check\_polar15.py --dimension 14 certs/polytope14\_second\_facets.txt}
\out{POLAR 27175 vertices, distance 15}
\cmd{python3 verify/check\_diameter.py certs/polytope14\_second\_facets.txt}
\out{diameter 15, attained by 1 pair}
\out{no walk of 14 edges joins e\_d and -e\_d}
\out{PASS}
\cmd{python3 verify/verify\_polytope15.py --dimension 14 certs/polytope14\_second.txt}
\out{ACCEPT dimension 14, 28 vertices, 27175 facets, width 15}
\cmdhead{The polytope $P_{15}$ (Table~\ref{tab:polytope15})}
\cmd{python3 verify/check\_polar15.py certs/polytope15\_facets.txt}
\out{POLAR 49056 vertices, distance 16}
\cmd{python3 verify/check\_diameter.py certs/polytope15\_facets.txt}
\out{diameter 16, attained by 1 pair}
\out{no walk of 15 edges joins e\_d and -e\_d}
\out{PASS}
\cmd{python3 verify/verify\_polytope15.py certs/polytope15.txt}
\out{ACCEPT dimension 15, 30 vertices, 49056 facets, width 16}
\cmd{python3 verify/verify\_simplicial\_width.py certs/polytope15.txt 16}
\out{ACCEPT dimension 15, 30 vertices, 49056 facets (all simplices), 367920 ridges, width 16}
\cmdhead{Proposition~\ref{prop:links}, and the example of dimension 6 (Section~\ref{sec:search})}
\cmd{python3 search/links\_exact.py certs/prismatoid19.txt certs/prismatoid20.txt\brk certs/spark\_prismatoid20\_flex28-a.txt}
\out{  both counts agree in all 20 configurations; no link has exactly two type changes}
\out{  both counts agree in all 21 configurations; no link has exactly two type changes}
\out{  both counts agree in all 21 configurations; no link has exactly two type changes}
\cmd{python3 search/check\_links.py}
\out{the three counts agree in all 411 configurations; every link has zero or an even number of at least four type changes}
\cmd{python3 verify/verify\_polytope15.py certs/prismatoid21\_dim6.txt --legacy --control-width 7}
\out{CONTROL dimension 6, 21 vertices, 382 facets, width 7}
\cmdhead{The data of the Lean proofs are the data of the certificates}
\cmd{python3 verify/check\_lean\_data.py}
\out{PASS: the Lean matrices, points and second pair are those of the certificates and of Proposition 4}

}

\smallskip\noindent
With the paper sources in the folder, \texttt{python3 build/make\_tables.py}
runs these programs again, also on every single deletion and rounding of
Remarks~\ref{rem:nineteen} and~\ref{rem:twenty} and on every lifting step
of Tables~\ref{tab:lifts} and~\ref{tab:lifts20}. It takes about ten minutes
and must leave \texttt{build/tables/} unchanged.

\smallskip\noindent
From the \texttt{lean/} directory run the following command with Python,
Elan and Lake installed. It uses Lean~4.36.0 and fetches the pinned
Mathlib cache if needed. The compiler reports two style warnings, an
unused pattern variable in \texttt{CoverCheck.lean} (line~43) and a
deprecated lemma name in \texttt{Ridge.lean} (line~17). With the dependencies
already cached, the run took 10 minutes 29 seconds on a 20-core NVIDIA GB10;
at most 16 of the 18 allowed workers ran at once.

{\footnotesize\raggedright\frenchspacing
\cmd{python3 verify-public.py --workers 18}
\out{PASS: 16 required results; 13787 local theorems, three allowed axioms}
\out{PASS: 164 proof modules compiled and replayed}
}

% The address block follows; the space keeps it apart from the last command output.
\bigskip

\begin{thebibliography}{10}

\bibitem{acs}
Xavier Allamigeon, Quentin Canu, and Pierre-Yves Strub, \emph{A formal disproof
  of {Hirsch} conjecture}, Proceedings of the 12th {ACM SIGPLAN} International
  Conference on Certified Programs and Proofs, Association for Computing
  Machinery, 2023,
  \href{https://doi.org/10.1145/3573105.3575678}{doi:10.1145/3573105.3575678},
  \href{https://arxiv.org/abs/2301.04060}{arXiv:2301.04060}, pp.~17--29.

\bibitem{bdhs}
David Bremner, Antoine Deza, William Hua, and Lars Schewe, \emph{More bounds on
  the diameters of convex polytopes}, Optimization Methods and Software
  \textbf{28} (2013), no.~3, 442--450,
  \href{https://doi.org/10.1080/10556788.2012.668906}{doi:10.1080/10556788.2012.668906},
  earlier version \href{https://arxiv.org/abs/0911.4982}{arXiv:0911.4982}.

\bibitem{bremner-schewe}
David Bremner and Lars Schewe, \emph{Edge-graph diameter bounds for convex
  polytopes with few facets}, Experimental Mathematics \textbf{20} (2011),
  no.~3, 229--237,
  \href{https://doi.org/10.1080/10586458.2011.564965}{doi:10.1080/10586458.2011.564965},
  \href{https://arxiv.org/abs/0809.0915}{arXiv:0809.0915}.

\bibitem{criado-santos}
Francisco Criado and Francisco Santos, \emph{Topological prismatoids and small
  simplicial spheres of large diameter}, Experimental Mathematics \textbf{31}
  (2022), no.~2, 461--473,
  \href{https://doi.org/10.1080/10586458.2019.1641766}{doi:10.1080/10586458.2019.1641766},
  \href{https://arxiv.org/abs/1807.03030v3}{arXiv:1807.03030v3} (numbering
  cited here).

\bibitem{dantzig}
George~B. Dantzig, \emph{Linear programming and extensions}, Princeton
  University Press, Princeton, NJ, 1963,
  \href{https://doi.org/10.1515/9781400884179}{doi:10.1515/9781400884179}.

\bibitem{drums}
Alex Davies, Prateek Gupta, S{\'e}bastien Racani{\`e}re, Grzegorz Swirszcz,
  Adam~Zsolt Wagner, Theophane Weber, and Geordie Williamson, \emph{Drums of
  high width}, Proceedings of the London Mathematical Society \textbf{130}
  (2025), no.~3, e70031,
  \href{https://doi.org/10.1112/plms.70031}{doi:10.1112/plms.70031},
  \href{https://arxiv.org/abs/2503.09919v1}{arXiv:2503.09919v1} (numbering
  cited here).

\bibitem{epoch}
{Epoch AI}, \emph{The {Hirsch} conjecture in dimension 4}, 2026, FrontierMath
  open problem,
  \url{https://epoch.ai/frontiermath/open-problems/hirsch-conjecture}, accessed
  28 November 2026.

\bibitem{gmw}
Jo{\~a}o Gouveia, Antonio Macchia, and Amy Wiebe, \emph{General
  non-realizability certificates for spheres with linear programming}, Journal
  of Symbolic Computation \textbf{114} (2023), 172--192,
  \href{https://doi.org/10.1016/j.jsc.2022.04.013}{doi:10.1016/j.jsc.2022.04.013},
  \href{https://arxiv.org/abs/2109.15247v1}{arXiv:2109.15247v1} (numbering
  cited here).

\bibitem{klee}
Victor Klee, \emph{Diameters of polyhedral graphs}, Canadian Journal of
  Mathematics \textbf{16} (1964), 602--614,
  \href{https://doi.org/10.4153/CJM-1964-061-2}{doi:10.4153/CJM-1964-061-2}.

\bibitem{klee-walkup}
Victor Klee and David~W. Walkup, \emph{The {$d$}-step conjecture for polyhedra
  of dimension {$d<6$}}, Acta Mathematica \textbf{117} (1967), no.~1, 53--78,
  \href{https://doi.org/10.1007/BF02395040}{doi:10.1007/BF02395040}.

\bibitem{msw}
Benjamin Matschke, Francisco Santos, and Christophe Weibel, \emph{The width of
  five-dimensional prismatoids}, Proceedings of the London Mathematical Society
  \textbf{110} (2015), no.~3, 647--672,
  \href{https://doi.org/10.1112/plms/pdu064}{doi:10.1112/plms/pdu064},
  \href{https://arxiv.org/abs/1202.4701v2}{arXiv:1202.4701v2} (numbering cited
  here).

\bibitem{openai}
{OpenAI}, \emph{Superpolynomial graph diameter of simple polytopes}, OpenAI
  Math Release preprint, 24 November 2026,
  \href{https://github.com/openai/math/blob/3344da59991ed94f9ba711217b29c1d760badfa6/preprints/Superpolynomial-graph-diameter-of-simple-polytopes-November-24-2026/paper.pdf}{\nolinkurl{github.com/openai/math},
  commit \texttt{3344da5}}.

\bibitem{pfeifle}
Julian Pfeifle, \emph{Positive {Pl{\"u}cker} tree certificates for
  non-realizability}, Experimental Mathematics \textbf{33} (2024), no.~1,
  69--85,
  \href{https://doi.org/10.1080/10586458.2021.1994487}{doi:10.1080/10586458.2021.1994487},
  \href{https://arxiv.org/abs/2012.11500}{arXiv:2012.11500}.

\bibitem{santos-gaceta}
Francisco Santos, \emph{Sobre un contraejemplo a la conjetura de {Hirsch}}, La
  Gaceta de la RSME \textbf{13} (2010), no.~3, 525--538,
  \url{https://gaceta.rsme.es/abrir.php?id=944}.

\bibitem{santos}
Francisco Santos, \emph{A counterexample to the {Hirsch Conjecture}}, Annals of
  Mathematics \textbf{176} (2012), no.~1, 383--412,
  \href{https://doi.org/10.4007/annals.2012.176.1.7}{doi:10.4007/annals.2012.176.1.7},
  \href{https://arxiv.org/abs/1006.2814}{arXiv:1006.2814}.

\bibitem{sst}
Francisco Santos, Tamon Stephen, and Hugh Thomas, \emph{Embedding a pair of
  graphs in a surface, and the width of 4-dimensional prismatoids}, Discrete \&
  Computational Geometry \textbf{47} (2012), no.~3, 569--576,
  \href{https://doi.org/10.1007/s00454-011-9361-9}{doi:10.1007/s00454-011-9361-9},
  \href{https://arxiv.org/abs/1104.2630}{arXiv:1104.2630}.

\bibitem{hopper}
Grzegorz {\'S}wirszcz, Adam~Zsolt Wagner, Geordie Williamson, Sam Blackwell,
  Bogdan Georgiev, Alex Davies, Ali Eslami, S{\'e}bastien Racani{\`e}re,
  Theophane Weber, and Pushmeet Kohli, \emph{Advancing geometry with {AI}:
  Multi-agent generation of polytopes}, Advances in Theoretical and
  Mathematical Physics \textbf{30} (2026), no.~1, 41--63,
  \href{https://doi.org/10.4310/ATMP.260413001421}{doi:10.4310/ATMP.260413001421},
  preprint posted in 2025,
  \href{https://arxiv.org/abs/2502.05199v1}{arXiv:2502.05199v1} (numbering
  cited here).

\end{thebibliography}
\end{document}